\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[title]{appendix}
\usepackage{hyperref}
\newcommand{\TitleRoot}[1]{\ensuremath{\sqrt{#1}}}\DeclareUnicodeCharacter{221A}{\texorpdfstring{\TitleRoot}{\unichar{"221A}}}
\DeclareUnicodeCharacter{00B7}{\texorpdfstring{\ensuremath{\cdot}}{\unichar{"00B7}}}
\hypersetup{pdfauthor={Peter Graham},
 pdftitle={Breaker wins the Chvátal–Erdős triangle game once the bias passes about √2·√n},
 colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}
\newtheorem{theorem}{Theorem}
\newtheorem{step}{Step}
\newcommand{\mass}[1]{v(#1)}
\newcommand{\pos}[1]{\bigl(#1\bigr)_+}
\newcommand{\eps}{\epsilon}
\newcommand{\dd}{\,d}
\newcommand{\cl}{\mathcal B}
\newcommand{\qtri}{q_{\triangle}}
\title{Breaker wins the Chvátal–Erdős triangle game once the bias passes about √2·√n}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 28, 2026}
\begin{document}
\maketitle
\begin{abstract}
In 1978 Chvátal and Erdős asked how many edges per turn Breaker needs
to stop Maker, who takes one edge per turn, from building a triangle
in the complete graph on $n$ vertices.
We prove that with Maker moving first the least such number is
$(\sqrt2+o(1))\sqrt n$, matching the lower bound from their star strategy.
This answers a question of Lüderssen, Nießen and Rathke by showing that
letting Breaker save unused moves for later turns leaves the leading constant unchanged.
Following a suggestion of Glazik and Srivastav, we allow Maker to build large
stars and, like Nesan, study edges joining their centers.
Breaker uses a potential to control Maker's edges across all pairs of vertex
sets simultaneously, so we can apply Scott's regularity theorem after a star has grown.
Lean checks both bounds and the limit.

This work has not yet been reviewed by experts.
The proof, Lean formalization and text were produced by AI models from
OpenAI, Anthropic and Google, working under the author's direction.
\end{abstract}

\section{Introduction}

On the complete graph $K_n$ with $n\ge3$, Maker moves first.
The \emph{bias} $q$ is a nonnegative integer. Each turn Maker takes
one free edge, then Breaker takes $q$ free edges or all that remain
if fewer are available. Breaker cannot save moves for later turns.
Maker wins by owning a triangle. Breaker wins if the board fills without one.
Write $\qtri(n)$ for the least bias for which Breaker has a winning strategy.
At $q=0$ Maker wins unopposed, so $\qtri(n)\ge1$.

\begin{theorem}\label{thm:main}
For every real $\beta>2$ there is an $n_0$ such that Breaker wins for all
integers $n\ge n_0$ and $q\ge1$ with $q^2\ge\beta n$. Consequently
$\lim_{n\to\infty}\qtri(n)/\sqrt n=\sqrt2$.
\end{theorem}

Chvátal and Erdős introduced the problem in 1978 with Breaker moving first.
They showed that Maker wins for $q<\sqrt{2n+2}-5/2$ and Breaker wins
for $q\ge2\sqrt n$ \cite[Theorem 5.1]{ce}. With Maker moving first,
their star argument runs as follows \cite[Lemma 2.1]{budget}.
Maker plays at a fixed vertex until its edges run out. If the star
has $d$ leaves, Breaker must by then have taken the $n-1-d$ other edges
at its center and all $\binom d2$ leaf pairs, or Maker can win at once.
Thus $qd\ge n-1-d+\binom d2$, giving $q\ge\sqrt{2n-2}-3/2$ for a Breaker win.

Beck \cite{beck} extended the Erdős--Selfridge potential method to biased
games. Bednarska and Łuczak \cite{bl} determined the order of the bias for
building a fixed graph with at least three nonisolated vertices and conjectured
a sharp leading constant \cite[Conjecture 3]{bs}. Theorem~\ref{thm:main} gives
the triangle case. Balogh and Samotij \cite[Theorems 4--5]{bs}
proved the upper constant $2-1/24$, discussed a refinement to $1.935$ and
showed how to delay a triangle for order $n^{3/2}$ turns at every fixed
constant above $\sqrt2$.

Glazik and Srivastav \cite[Strategy 1 and Theorem 9]{gs} used vertex
potentials to keep Maker degrees below $q/2$, giving Breaker the constant
$\sqrt{8/3}$. They took the largest Maker-winning bias as their threshold
\cite[Section 1.1]{gs} and suggested allowing larger stars.
In concurrent work dated
December 27, 2026, Nesan \cite[Theorem 1]{nesan} proved that Breaker wins
for $q\ge10^{16}$ and $48077q^2\ge125000n$, giving the constant
$\sqrt{125000/48077}\approx1.6125$. Nesan's proof counts edges across a cut
and uses the histories of the leaves of two stars. Nesan credits an OpenAI
model with the proofs and leaves the constant $\sqrt2$ open.

Lüderssen, Nießen and Rathke \cite[Theorem 1.3]{budget} proved the exact
threshold $\lceil\sqrt{2n-2}-3/2\rceil$ when Breaker can save unused moves
in a \emph{budget} for later turns. They asked whether saving moves lowers
the leading constant. Theorem~\ref{thm:main} shows that it does not. The exact
threshold in ordinary play remains open, including who wins in general at
$q^2=2n$.

\paragraph{Proof overview.}
When Maker takes $xy$, each free edge from $x$ to a Maker neighbor of
$y$, or from $y$ to a Maker neighbor of $x$, would complete a triangle.
Breaker must take all these edges immediately. Before the number of such
threats can exceed $q$, some vertex $u$ must have at least a fixed
positive fraction of all vertices as free neighbors $w$ for which playing
$uw$ would create nearly $q$ threats. We call these vertices \emph{partners}.

Breaker's potential bounds Maker's edges across all pairs of vertex sets
at once. It also controls edges for which unusually many Maker neighbors
of one endpoint are still free to the other. These bounds let us choose
a single regularity partition after play and apply it throughout the
history of one partner $w$. We order the leaves of Maker's star at $w$
by the time each joined it. Comparing two arrival times bounds threats
from earlier leaves. The remaining threats would use more free edges
at $w$ than are available. Appendix~\ref{app:ineq} gives the final calculation.

\section{Proof of Theorem~\ref{thm:main}}\label{proof}

Set $b=\min\{\beta,3\}$. It suffices to play with $q=\lceil\sqrt{bn}\rceil$.
With a larger bias Breaker simulates this game, replacing already taken
edges by arbitrary free ones and taking the surplus arbitrarily. Every
real Maker move stays legal in the simulation. Write $V=V(K_n)$. For $B\subseteq V$ put
\[
 a=1-2n/q^2,\qquad \tau=(1-2/b)/200\le a/200,\qquad \mass{B}=|B|/q^2 .
\]
Thus $\mass B$ measures the size of $B$ in units of $q^2$.
Appendix~\ref{app:constants} fixes all constants before play, including
$A,L,\eps,\lambda,\nu_1,R,\delta,m,b_1,E,\xi$ used below. In particular,
$\theta'=\tau/4$, $c_0=\nu=\tau/16$, $\eta=\tau^2/64$,
$\theta=\eta/2$ and $h=2/c_0$.

\subsection{Counting Breaker's claims}

Write $N(x),F(x)$ for the Maker and free neighbors of $x$ and
$d(x)=|N(x)|/q$. Starting with no immediate win for Maker, a move $xy$
creates exactly
\[
 T(x,y)=|N(x)\cap F(y)|+|N(y)\cap F(x)|
\]
immediate winning edges, counted just before the move. Breaker takes
these threats, then makes $cq=q-T(x,y)$ further claims. Only these
further edges are called \emph{claims} below. Breaker visits the endpoints
in a fixed order. At each he makes up to $\lfloor\theta cq/2\rfloor$
\emph{direct claims}, taking incident free edges of largest current $T$
one at a time until he reaches this number or none remain. A potential
directs the remaining claims. Ties follow a fixed order. If he cannot take
all threats he plays arbitrarily, and on a short final turn he takes
everything. A full turn includes $q$ Breaker edges. Times refer to
ends of turns unless specified otherwise.

A test assigns weights $g(f)\in[0,1]$ to free edges. The weights are
initialized on the empty board and updated immediately after each Maker
move. They then stay fixed through the next Maker move.
Each increase on a surviving edge is at most $L/q$. Write $g(e)$ for the
old weight on Maker's edge, $g(f)$ for the updated weight on a claim.

\begin{step}[Counting claims]\label{step:count}
For any fixed family of at most $e^{An}$ such tests depending only on
past play, Breaker can ensure on every initial segment of full turns with $c\ge c_0$ throughout that
\begin{equation}\label{eq:pay}
 (1-\eta)\sum_{e\ {\rm Maker}} cq\,g(e)
 \le\sum_{f\ {\rm claim}}g(f)+\eps n^2 .
\end{equation}
For each vertex the same holds for the indicator of its incident edges
with error $\eps q^2$.
\end{step}

The proof of Step~\ref{step:count} in Appendix~\ref{app:rule} charges each
test for Maker's moves and pays it back with claims. We include all
rectangles $B\times C$, testing whether an edge has one end in $B$
and the other in $C$. Applying \eqref{eq:pay} also to the square
of $B\cap C$ accounts for both orientations of internal edges. The number
of ordered Maker edges from $B$ to $C$ is therefore at most
\begin{equation}\label{sparse}
 (h/q)(|B||C|+2\eps n^2).
\end{equation}
At the $i$th Maker edge $xz$ at $x$, the threats incident to $x$ plus $cq$ number
at least $q-i+1$. Summing and using the vertex test gives, for $d(x)\le1$,
\begin{equation}\label{row}
 \mass{F(x)}\le ((1-d(x))^2-a)/2+\eta+\eps .
\end{equation}
Indeed the loss $\eta\sum cq$ is at most $\eta q^2$. At $d(x)=1$ the
right side of \eqref{row} is negative. Since $d(x)$ increases in steps
of $1/q$, it can never reach $1$, so the bound applies throughout.

Suppose for a contradiction that Maker wins. Some free pair must reach $T\ge(1-c_0)q$ at the
end of a turn. Otherwise every reply blocks all wins. Up to and including the first
such time all turns are full and $c\ge c_0$. The direct claims at the endpoints
give the following amplification, proved in Appendix~\ref{app:rule}.

\begin{step}[Finding many partners]\label{step:many}
If Maker wins, at some time $s$ in this prefix a vertex $u$ has a set $W$ of
$\lceil\lambda n\rceil$ free partners $w$ with $T(u,w)\ge(1-\theta')q$.
\end{step}

Fix $s,u,W$ as in Step~\ref{step:many}. Put $F=F_s(u)$, so $W\subseteq F$, and $S=\sqrt{a+2\mass F}\le1$.
By \eqref{row}, $S\le1-d_s(u)+\tau/4$. Thus every $w\in W$ has at least
$(S-\tau/2)q$ Maker neighbors in $F$.

\subsection{A single partition for the history of a star}

We divide the turns up to $s$ into consecutive intervals of
$\lfloor\nu_1q^3\rfloor$ turns, shortening the last. There are at most
$R$ intervals since $s\le n^2/(2q)\le q^3/8$. We use the free graphs at the
interval boundaries and the directed graphs $H_l$ recording from each
vertex its first $\lfloor l\nu q/4\rfloor$ Maker neighbors up to $s$
(or all if fewer), $0\le l\le\lfloor4/\nu\rfloor$.
Their respective mean densities are at most $1$ and $1/q$ by the turn count.

Scott's theorem \cite[Theorems 4 and 10]{scott} gives a partition into an exceptional set $V_0$ of size
at most $\delta n$ and at most $m$ classes of size at least $b_1n$, each
in $W$, $F\setminus W$ or $V\setminus F$. In each graph we may discard
ordered class pairs $(A,B)$ of total area $\sum |A||B|\le\delta n^2$.
On the other pairs, restricting both classes to subsets of relative size at
least $\delta$ changes the density by at most $\delta$ for free graphs
and $h\delta/q$ for $H_l$. Appendix~\ref{app:partition} gives the precise
theorem and deduction.

We include two tests for every possible such partition and choice of $W$.
For any ordered pair $(x,y)$ define the \emph{excess}
\[
 X(x,y)=\frac1q\sum_B
 \pos{|N(y)\cap B\cap F(x)|-|N(y)\cap B|\,|F(x)\cap B|/|B|},
\]
where $B$ runs over the nonexceptional classes ($|B|\ge b_1n$) and
$r_+=\max(r,0)$. This counts how far Maker's neighbors of $y$ are
overrepresented in the part of each class still free to $x$, in units of $q$.
On edges $wz$ with $w\in W$ and $z\notin W$ the tests use weights
$\phi(X(w,z))$ and $\phi(X(z,w))$, respectively, and elsewhere both
weights are zero. Here $\phi$ rises linearly from $0$ at $\nu$ to $1$
at $2\nu$ and is constant outside. The tests use only the first $q$
Maker neighbors at each vertex, which loses nothing through $s$ by \eqref{row}.

There are at most $4^n$ rectangles. Each vertex has at most $m+1$ class
labels including the exceptional set, and two choices for membership in $W$.
Thus rectangles and excess tests together number at most $4^n+2(2m+2)^n\le e^{An}$.
One update adds at most one neighbor and removes at most $q+1$ free
neighbors. The subtracted terms before division by $q$ thus fall in total
by at most $q(q+1)/(b_1n)\le8/b_1$. The weights rise by at most $L/q$.
This bound also applies between an update and the next move.

A \emph{join} is a Maker edge $wz$ played through time $s$ with
$w\in W$ and $z\notin W$. It is bad if either excess exceeds $2\nu$
just before that move. Appendix~\ref{app:partition} proves that
in each direction at most $En^2$ pairs ever have excess above $\nu$.
Each claim of positive weight uses one such pair permanently, whereas
each bad join has old weight at least $1-L/q\ge1/2$ in one test.
By \eqref{eq:pay} there are at most
$8(E+\eps)n^2/(c_0q)\le\nu|W|q/8$ bad joins.

\subsection{What one partner must satisfy}

Put $Z=W\cup V_0$ and let $\cl$ consist of the classes outside $Z$.
For $w\in W$ list its Maker neighbors outside $Z$ through $s$ as leaves
$z_i$ in order of joining. Write $B_i$ for the class of $z_i$.
Each integral over leaves denotes a finite sum with weight $1/q$ per leaf.
We often omit indices and $\dd i$ in single integrals. The \emph{mass} of
a set of leaves is the integral of its indicator, so the total mass is
$D=\int1\le1$. A pair of leaves has weight $1/q^2$.
We take all data just before each join. Set
\[
 s_i=1-d(z_i),\qquad x_i=|N(w)\cap F(z_i)|/q,\qquad
 c_i=1-x_i-|N(z_i)\cap F(w)|/q .
\]
For $B\in\cl$ let $u_{iB},o_i(B)$ be the fractions of $B$ free to $w,z_i$
respectively. Put $f_{iB}=|N(z_i)\cap B|/q$ and
$r_{iB}=|N(z_i)\cap B\cap F(w)|/q$. Each vertex of $N(z_i)\cap B\cap F(w)$
gives a new threat at $w$ and disappears from $F(w)$.

\begin{step}[Choosing a partner]\label{step:partner}
Some $w\in W$ has bad leaves of mass at most $\nu$, at most $2\nu q$ Maker
neighbors in $Z$, and for every $B\in\cl$ satisfies
\begin{equation}\label{capacity}
 (1-\eta)\int_{B_i=B}c_i\dd i+\int r_{iB}\dd i\le\mass B+\xi .
\end{equation}
Moreover, putting $e_{ii}=0$ and $e_{ij}=\min\{o_i(B_j),o_j(B_i)\}$
for $i\ne j$, we have
\[
 \int\pos{x_i-\int_{j<i} e_{ij}\dd j}\dd i\le6\nu .
\]
\end{step}

To prove Step~\ref{step:partner}, we count claims and threats together
in a rectangle for \eqref{capacity}. For the last assertion we compare
free shares at a boundary between joins. If both joins fall in one
interval, only the earlier leaf's losses since the preceding boundary
matter. Appendix~\ref{app:sym} gives the counts.

Keep this $w$. Set $n_{iB}=r_{iB}$ on good joins and zero on bad ones,
$m_i=\sum_B n_{iB}$ and $c'_i=1-m_i-\min\{x_i,\int_{j<i}e_{ij}\dd j\}$.
Then $c'_i\ge c_i\ge0$ and $\int(c'_i-c_i)\dd i\le6\nu+\nu+\mass Z\le8\nu$,
since new threats use distinct vertices at $w$. Write $c$ for $c'$ below.
The inner leaves ($z_i\in F$) have mass at least $S-\tau$.
Summing \eqref{capacity} over all classes, over inner classes, and with
weights $o_j(B)$, respectively, gives
\begin{equation}\label{limits}
 \int(c_i+m_i)\dd i\le(1-a)/2+2\tau,\quad
 \int_{\rm inner}c\le(S^2-a)/2+\tau,\quad
 \int e_{ij}c_i\dd i\le(s_j^2-a)/2+3\tau .
\end{equation}
Indeed the replacement costs at most $8\nu+\eta+m\xi\le\tau$, and
$\sum_B o_j(B)\mass B$ is bounded by \eqref{row} at the join of $z_j$.

The first inequality below follows from $X(w,z_i)$ for good joins
and $n_{iB}=0$ for bad ones. The next two follow because taken edges
remain taken and $q\le\tau b_1n$, respectively.
\begin{equation}\label{chance}
 \sum_B\pos{n_{iB}-f_{iB}u_{iB}}\le 2\nu,\quad
 \mass B\,u_{iB}\le\mass B-\int_{j<i}n_{jB}\dd j,\quad
 n_{iB}/q\le\tau\mass B .
\end{equation}

\subsection{The cost of new threats}

By construction $c_i+m_i\ge1-\int_{j<i}e_{ij}\dd j$. Integrating, using
symmetry and \eqref{limits}, gives
$\iint(1-e_{ij})\dd i\dd j\le(1-D)^2-a+4\tau\le t^2$, where $t=1-D$.
Put $K=1+(tD)^2$. Choose weights $0\le\chi_i\le1$ maximizing
\[
 \alpha=K^2z^2/2-\int\chi c,\qquad z=\int\chi .
\]
Compactness guarantees a maximizer. The inner indicator gives $\alpha\ge a/2-2\tau\ge a/4$
by \eqref{limits}, so $0<Q=\sqrt{2\alpha}/K\le z\le D$.

For each $j$ put $X_j=\int e_{ij}\chi_i\dd i$ and
$O_j=\int e_{ij}(1-\chi_i)\dd i$. Comparing the maximum with the
competitors $e_{ij}\chi_i$ and $\chi_i+e_{ij}(1-\chi_i)$ bounds
$2\int e_{ij}\chi_i c_i\dd i$ below by $K^2(X_j^2-Q^2)_+$ and
$2\int e_{ij}(1-\chi_i)c_i\dd i$ below by $K^2(O_j^2+2zO_j)$.
Hence
\[
 s_j^2\ge K^2 A_j+a-6\tau,\qquad
 A_j=O_j^2+2zO_j+(X_j^2-Q^2)_+ .
\]
Measure missing edges by $\omega_j=D-z/2-O_j-X_j/2$.
Set $\Omega=D-(z+Q)/2$ and $\rho=K\sqrt{D^2-Q^2}$. The elementary
estimate in Appendix~\ref{app:ineq} gives
$\rho(\Omega-\omega_j)\le K\sqrt{A_j}\,\Omega$.
Since $s_j\le1$, we have $s_j\ge K\sqrt{A_j}+(a-6\tau)/2$.

Put $W'=\int\chi\omega$. It is at most $t^2/2$ since symmetrizing
$\chi_j(1-\chi_i/2)$ gives $(\chi_i+\chi_j-\chi_i\chi_j)/2\le1/2$
against $1-e_{ij}$. Take $y=\min\{1,W'/(z\Omega)\}$, or $1$ if
$\Omega=0$. Thus $2yz\Omega\le t^2$ and
\begin{equation}\label{need}
 \int\chi s\ge z\bigl(\rho(1-y)+(a-6\tau)/2\bigr).
\end{equation}
For $y=1$ this uses only $s_j\ge(a-6\tau)/2$.
Counting each unordered pair once gives
$\int\chi_i\int_{j<i}e_{ij}\dd j\dd i\le\int\chi(O+X/2)$,
since $\chi_i\le\chi_i+\chi_j-\chi_i\chi_j$. Consequently
\begin{align*}
 \mu:=\int\chi_i m_i\dd i
 &\ge z-\int\chi c-z(D-z/2)+W'\\
 &\ge N:=zt+\alpha-(K^2-1)z^2/2+yz\Omega .
\end{align*}

There is a second cost. Each new threat reduces the free share for later
joins. For each class $B$ we start a sum $R_B$ at zero and add
$b_i=\chi_i n_{iB}/(q\mass B)$ at join $i$. By \eqref{chance},
$R_B\le1-u_{iB}$ before the addition and $b_i\le\tau$. Since new
threats at $w$ use distinct vertices of $B$, we have $R_B+b_i\le1$.
For $H(x)=\sum_{r=1}^6 x^r/r$ we have $H'(R_B)\le6$,
$u_{iB}H'(R_B)\le1$ and
$H(R_B+b_i)-H(R_B)\le H'(R_B)b_i+20b_i^2$ by Taylor's theorem.
We sum with weights $\mass B$. The linear terms cost at most
$\int\chi(1-s+6\tau)$ by \eqref{chance} and $\sum_B f_{iB}\le1-s_i$.
The remainder costs at most $20\tau\mu\le20\tau z$. Jensen's inequality,
adding zero with weight $1/2-\sum_B\mass B$, gives
\[
 L_6(\mu):=\tfrac12 H(2\mu)\le z-\int\chi s+26\tau z .
\]
But Appendix~\ref{app:ineq} gives $0\le N$ and
$L_6(N)\ge z(1-\rho(1-y))$. By monotonicity and \eqref{need} this
requires $(a-6\tau)/2\le26\tau$, contradicting $a\ge200\tau$.
This proves the Breaker bound. The lower bound in the introduction
and $\qtri(n)\le\lceil\sqrt{\beta n}\rceil$ for every fixed $\beta>2$
and all sufficiently large $n$ give the limit.\qed

\section{Formal verification}
Lean proves all of Theorem~\ref{thm:main}. See \texttt{TriangleGame.main} in \texttt{Challenge.lean}.
In \texttt{PlainGame.lean} Maker moves first and Breaker replies with $q$ free edges
or all that remain. A win for Breaker excludes a Maker triangle after every legal history.
The game allows $q=0$ as in Section~1. The upper bound concerns positive biases.
In the namespace \texttt{StarGame}, \texttt{breaker\_wins\_all} gives the upper bound,
\texttt{threshold} both bounds and \texttt{bias\_tendsto} the limit.
Lean uses its own choices of constants and proves the partition directly, without
Scott's general theorem. It checks the numerical contradiction
(\texttt{TheoremM.theorem\_M}), including the calculation in Appendix~\ref{app:ineq}.
The proof uses only propositional extensionality, classical choice and quotient soundness.
See \texttt{lean/README.md} in the accompanying code repository for replay instructions.

\begin{appendices}

\section{Choice of constants}\label{app:constants}

Here is one set of sufficient choices, in order. Write $b=\min(\beta,3)$ and
\[
 \tau=\frac{1-2/b}{200},\quad \theta'=\tau/4,\quad c_0=\tau/16,\quad
 \eta=\tau^2/64,\quad \theta=\eta/2,\quad h=2/c_0,\quad p=\eta c_0/8.
\]
Take the least positive integer $k$ with
$2^k/(k+2)^2>512(1+b^{-2})/((\theta')^2p)$. Set
\begin{align*}
 \gamma&=\theta'/(8(k+2)),&
 \lambda&=\min\{\gamma pb/4,\tau^2/768\},&
 \nu&=\tau/16,\\
 \nu_2&=\nu_3=\nu/(16h),&
 \nu_1&=\nu\nu_2/(64h),&
 R&=\lceil1/\nu_1\rceil.
\end{align*}
Put $E=\nu c_0\lambda/128$ and take
\[
 \delta=\min\left\{\lambda,\frac{\nu}{100(R+1)h^2},
                   \frac{E\nu^2\nu_3}{1000h}\right\},\qquad
 K_0=\lfloor4/\nu\rfloor+R+2.
\]
Use $M$ from Scott's theorem with $K_0$ matrices, lower bound $2$ and
tolerance $\delta^2/(100K_0)$. Set $m=3M$, $b_1=\delta/(16M)$ and
\begin{align*}
 U&=(R+3)(m+2)+R+1,&
 \xi&=\frac{\nu}{100(R+1)(m+1)(h+1)},\\
 A&=\log(4m+8),&
 L&=(1+8/b_1)/\nu.
\end{align*}
Finally put $\epsilon=\min\{\eta,b_1^2/2,\delta/(4(m+1)^2),E,
\lambda\xi/(32hU)\}$. Choose $n\ge\max\{16,M,1/\lambda\}$ large enough that
$q=\lceil\sqrt{bn}\rceil\le2\sqrt n$ satisfies
\[
 \max\{2/\gamma,1/p,8/\nu,2L\}\le q\le \tau b_1n,\qquad
 \nu_1q^3\ge2,
\]
and, with $\kappa_1=4\log n/(\epsilon q^2)$, $\kappa_2=2A/(\epsilon n)$
and $\kappa=\max\{\kappa_1,\kappa_2\}$,
\[
 \kappa q\le\theta c_0/10,\qquad
 2L\kappa_2\le1/2,\qquad
 (An+4\log n)/\kappa_2+2Ln^2/q\le\epsilon n^2.
\]
These hold eventually since $\kappa q\to0$ and the last left side divided
by $n^2$ tends to $\epsilon/2$.
\section{The potential and the direct claims}\label{app:rule}

\begin{proof}[Proof of Step~\ref{step:count}]
Each test starts with debt $P_g=0$. The rate $k_g$ from
Appendix~\ref{app:constants} is $\kappa_1$ for vertex tests and
$\kappa_2$ for the other tests. Their initial coefficients $w_g$
are $1$ and $e^{-An}$, respectively. Put
\[
 \Phi=\sum_g w_ge^{k_gP_g},\qquad
 V(f)=\sum_g w_g k_g e^{k_gP_g}g(f),\qquad M_*=\max_{f\ {\rm free}}V(f),
\]
where $M_*=0$ if no free edges remain. Write $\Phi_2$ for the
contribution to $\Phi$ from tests other than vertex tests.

In a turn with $C=cq$, Breaker adds $(1-\eta)C g(e)$ to each debt,
updates the tests and multiplies the coefficients of all tests except
vertex tests by $1-2L\kappa_2$. After taking threats and making direct
claims, he uses each remaining claim on a free edge maximizing $V(f)$.
Each claim $f$, including a direct one, subtracts $g(f)$ from each debt.
Breaker resets negative debts to zero only at the end of the turn.

Let $M_0$ and $M'$ denote the maximum before the turn and just before
resetting. From $e^x\le1+x+x^2\le1+2x$ for $0\le x\le\kappa q$,
the debt increase costs at most $(1-\eta)C(1+\kappa q)M_0$ in $\Phi$.
The coefficient change saves at least $2L\kappa_2\Phi_2$, using the
initial $\Phi_2$ of the turn. During the reply $V(f)$ cannot increase
on edges that remain free. Thus
\[
 M'\le(1+2\kappa q)M_0+\Delta,\qquad
 \Delta=(1+2\kappa q)L\kappa_2\Phi_2/q .
\]
The saving covers $q\Delta$. Each of at least $(1-\theta)C$ maximizing
claims saves at least $(1-\kappa)M'$ by $1-e^{-x}\ge x(1-x)$.
Hence the change of $\Phi+qM_*$ before resetting is at most
\[
 [(1-\eta)C(1+\kappa q)-q]M_0+
 [q-(1-\theta)(1-\kappa)C]M'-q\Delta
 \le(-\theta c_0+4\kappa q)qM_0\le0 .
\]
Here the coefficient of $M'$ is nonnegative. Resetting adds at most
$(1+\kappa q)(n+1)$ to the combined potential. Including the initial
value and at most $n^2/(2q)$ turns gives a bound $n^2(n+1)$.
For vertex tests $\kappa_1P_g\le4\log n$. For other tests, using
$\log(1-x)\ge-2x$ for $0\le x\le1/2$ gives
$P_g\le(An+4\log n)/\kappa_2+2Ln^2/q\le\eps n^2$.
Resets only raise debts, proving the claim.
\end{proof}

\begin{proof}[Proof of Step~\ref{step:many}]
Set $g=\lfloor\gamma q\rfloor$, $H=\lfloor2pq\rfloor$ and
$\ell=\lceil(1-\theta')q\rceil$. The allowance of $\lfloor\theta cq/2\rfloor$ direct claims at each endpoint is at
least $H$. Since $g\ge\gamma q/2$, $H\ge pq$ and $n\le q^2/b$,
\[
 gH/2\ge\lambda n,\qquad n^2/(2q)<2^k g^2H,\qquad
 \ell+(k+1)(3g+1)+4g\le(1-c_0)q .
\]
For the last inequality use $1\le\gamma q/2$ and the formula for $\gamma$.

A visit to $x$ is a Maker move at $x$. While $xy$ remains free, $T(x,y)$
rises by at most one per visit to either end and never otherwise.
Call an interval hot at $x$ at level $l$ if it contains at least $2g$
visits to $x$ and a single free pair $xy$ has $T\ge l$ throughout,
including the initial and final positions. At the first high pair of the
main proof take the last crossing up to $\ell+(k+1)(3g+1)$.
From the position just after this crossing there are at least $4g$
further visits to the ends, so one end gives a hot interval.

Suppose an interval is hot at $x$ at level $l+3g+1$. Split off two
disjoint subintervals of turns with $g$ visits each and keep the shorter.
The witness pair survives, so every visit makes at least $H$ direct
claims at $x$. The chosen partners are distinct, and each had $T\ge l+3g$
with $x$ before that turn, since the current maximum dominates the
witness and the move added at most one. If at least $gH/2$ of them
had $T\ge l$ at the start of the shorter subinterval we are done. Otherwise
at least $gH/2$ crossed up to $l$ in that subinterval. After its last crossing
each had at least $2g$ visits before its removal, since $x$ had at most
$g$. Thus any such partner gives a hot subinterval at level $l$, with
$x$ as witness. Counting visits at both ends, the subinterval has length
at least $g^2H/2$, so the original hot interval has length at least $g^2H$.
After $k$ halvings the length is strictly smaller than this, forcing
success at or above $\ell$.
\end{proof}

\section{Simultaneous regularity and the excess tests}\label{app:partition}

\noindent\textbf{Scott's simultaneous regularity theorem} \cite[Theorems 4 and 10]{scott}. \begingroup\itshape
For $0<\sigma<1$ and positive integers $l,k$ there is $M$ such that
any $k$ nonnegative matrices of the same dimensions, both at least $M$,
have common row and column partitions as follows. On each side an
exceptional part contains less than a $\sigma$ fraction of the indices.
The remaining parts on each side have equal size, with $P$ row parts
and $Q$ column parts, $l\le P,Q\le M$. For each matrix at most
$\sigma PQ$ nonexceptional blocks fail the following condition.
Restricting rows and columns to subsets each of relative size at least
$\sigma$ changes the block mean by at most $\sigma$ times the whole matrix mean.
For square matrices on the same index set the two partitions can coincide.
\par\endgroup

Zero matrices satisfy the condition automatically. Scott normalizes each
other matrix to have mean one. His energy sums a convex function of
the block means, weighted by block area. The function is quadratic near
zero and linear beyond a cutoff. If too many blocks fail the condition,
Scott shows that enough of them have moderate mean to give a strict
energy increase by splitting along the subsets witnessing failure.
For square matrices he splits a block and its transpose together, using
the gain in just one orientation if necessary. Thus the partitions can
coincide even for directed graphs. We take the common refinement of
these splits across all $k$ matrices on both axes. By convexity no block
loses energy under further refinement, so the total increases before
Scott restores equal part sizes.

We apply Scott's theorem with $\sigma=\delta^2/(100K_0)$, $l=2$, padding to $K_0$
graphs with zero matrices. A nonexceptional part has size between
$n/(2M)$ and $2n/P$ for $P$ parts. Split it by $W,F\setminus W,V\setminus F$,
moving pieces smaller than $\delta/8$ of the parent to the exception.
The exception has size at most $(\sigma+3\delta/8)n$, and retained
pieces have size at least $b_1n$. The union of irregular parent blocks
has area at most $4K_0\sigma n^2$. Elsewhere both the child and any
restriction of relative sizes at least $\delta$ occupy at least
$\delta^2/8$ on each parent side. Comparing both means to the parent
costs at most $2\sigma$ times the whole mean. This proves the partition
property, also for arbitrary upper bounds on the means in place of the
actual means.

\paragraph{Counting pairs over all times.}
Fix $w$ and one $H_l$. Write $P_z$ for its out-neighbors and
$d_{AB}$ for its density on classes $A,B$, set to zero on irregular
pairs. By \eqref{sparse} and $2\eps\le b_1^2$, $d_{AB}\le2h/q$.
For $z\in A$ and any $Y\subseteq V$ put
\[
 U_z(Y)=\sum_B\pos{|P_z\cap B\cap Y|-|P_z\cap B|\,|B\cap Y|/|B|},
 \qquad V_z=\sum_B\pos{|P_z\cap B|-d_{AB}|B|}.
\]
Here all classes outside $V_0$ count. We claim
\begin{equation}\label{dev}
 \sum_{z\notin V_0}(U_z(Y)+V_z)\le12h\delta n^2/q .
\end{equation}
For a block let $J\subseteq A$ be the rows with positive summand in
$U_z(Y)$. On a regular block with $|J|\ge\delta|A|$ and
$|Y\cap B|\ge\delta|B|$, comparing $J\times(Y\cap B)$ and $J\times B$
to the block mean costs at most $2h\delta|A||B|/q$. For a smaller
set use \eqref{sparse}, giving $h(\delta|A||B|+2\eps n^2)/q$.
For irregular blocks replace $\delta$ by $1$ in this last bound.
The same estimates hold for $V_z$ by comparing its positive rows
on $B$ to the block. Sum using the irregular area and
$2m^2\eps\le\delta/2$ to get \eqref{dev}.

Along the decreasing chain $F(w)$, including moments just after Maker
moves, retain the first set and then the next set after each loss
exceeding $\nu_3n$ since retention. There are at most $1+1/\nu_3$
retained sets. At any time $F(w)=Y\setminus\Delta$ for such a set
with $|\Delta|\le\nu_3n$. The subtracted terms in $U_z$ fall by at most
$V_z+2h\nu_3n/q$. Choose $l$ by rounding $4d(z)/\nu$ down.
Replacing $P_z$ by the current neighbors adds at most $\nu q/4+1$.
Thus $X(w,z)>\nu$ entails $U_z(Y)+V_z\ge\nu q/2$ for some level
and retained set. Counting $V_0$ in full, \eqref{dev} gives at most
\[
 \delta n+(5/\nu)(2/\nu_3)\frac{24h\delta n^2}{\nu q^2}
 \le En
\]
possible $z$. For the reverse bound fix $z\notin W$, use the chain $F(z)$,
approximate $N(w)$ by the out-neighbors in $H_l$ and sum over $z$.

\section{Comparing the two times of arrival}\label{app:sym}

\begin{proof}[Proof of Step~\ref{step:partner}]
For a fixed $B$, let $W_1$ be the partners violating \eqref{capacity}.
Apply \eqref{eq:pay} to $W_1\times B$ and add the new threats counted
there. They are distinct from the claims, so
$|W_1|\xi q^2\le\eps n^2$. Also, for any fixed set $Y$, at most
$2h\eps n/\xi$ partners violate
\begin{equation}\label{crowd}
 |N_s(w)\cap Y|/q\le h\mass Y+\xi .
\end{equation}
Indeed apply \eqref{sparse} to the violators and $Y$.

Use \eqref{crowd} for $Z$, each $B\in\cl$, and the following sets.
For each boundary $r$ and $B$, let $E_{rB}$ consist of vertices outside
$Z$ whose class makes an irregular free block with $B$ or whose free
share in $B$ differs from the block density by more than $\delta$.
In a regular block each sign of deviation affects at most a $\delta$
fraction of rows, by taking those rows as a restriction. Thus
$\sum_B\mass B\mass{E_{rB}}\le3\delta$.
For each interval $r$ let $A_r$ consist of vertices losing more than
$\nu_2q^2$ free neighbors during it. Counting endpoints gives
$|A_r|\le2\nu_1q^3(q+1)/(\nu_2q^2)\le4\nu_1q^2/\nu_2$.
There are at most $U$ requirements including \eqref{capacity}.
Their exceptions total at most $2hU\eps n/\xi\le|W|/16$.
At most $|W|/8$ partners have more than $\nu q$ bad joins. Choose a
remaining $w$. It has at most $(3h\lambda/2+\xi)q\le2\nu q$ neighbors
in $Z$, by $|Z|\le3\lambda n$.

For good $i$, the bound on $X(z_i,w)$ now gives
$x_i\le\int_{j<i}o_i(B_j)\dd j+2\nu+2\nu$.
For $j<i$ with a boundary between the joins, monotonicity bounds
$o_i(B_j)$ above and $o_j(B_i)$ below by the corresponding shares
at that boundary. Except on the sets $E_{rB}$, the two boundary shares
differ by at most $2\delta$, since free edges are undirected.
The total exceptional pair mass in either orientation combined is at most
\[
 2(R+1)\sum_B(h\mass B+\xi)(h\mass{E_{rB}}+\xi)
 \le 2(R+1)(3h^2\delta+(m+1)h\xi+m\xi^2),
\]
where the sum on the left uses the worst boundary $r$.

If both joins lie in interval $r$, compare at its left boundary instead.
For $z_j\notin A_r$, let $l_B$ be its loss in $B$ from that boundary to its join.
Integrating the additional error over $i$ gives at most
$\sum_B(h\mass B+\xi)l_B/|B|\le h\nu_2+m\xi$, still valid after integration over $j$ since $D\le1$.
For $z_j\in A_r$ multiply the mass of later leaves in that interval by
$h\mass{A_r}+\xi$ and sum over intervals, obtaining at most
$4h\nu_1/\nu_2+\xi$ in all. The exceptional pair bound, $2\delta$,
$h\nu_2+m\xi$ and $4h\nu_1/\nu_2+\xi$ sum to less than $\nu$ by
Appendix~\ref{app:constants}. Allowing another $\nu$ for bad leaves
proves the stated $6\nu$ bound.
\end{proof}

\section{Two numerical inequalities}\label{app:ineq}

\paragraph{One leaf.}
Set $A=D/z$, $r=Q/z$, $p=O_j/z$ and $d=(X_j/z-r)_+/2$.
Then $A\ge1$, $0\le p\le A-1$ and $0\le d\le(1-r)/2$.
To prove $\rho(\Omega-\omega_j)\le K\sqrt{A_j}\,\Omega$ it suffices,
after replacing $(X_j-Q)/2$ by its positive part and squaring, to show
\[
 (p^2+2p+4d(r+d))(A-(1+r)/2)^2-(A^2-r^2)(p+d)^2\ge0 .
\]
This is concave in $p$. At $p=0$ factor out $d$, and at $p=A-1$
factor out $g=(1-r)/2-d$. Each quotient is affine in $d$.
Writing $\Delta=A-(1+r)/2$, the first quotient at $d=0,(1-r)/2$ equals
$4r\Delta^2$ and
$(A-1)((A-1)(3+5r)+2(1-r)(1+2r))/2$.
The second at $g=0,(1-r)/2$ equals
$2\Delta((A-1)^2+r(1-r))$ and
\[
 (A-1)\bigl(1-r+5(A-1)(1-r)/2+2(A-1)^2\bigr).
\]
All are nonnegative.

\paragraph{The finite calculation.}
In this calculation only, write $c=z/D$, $r=Q/z$, $k=(tD)^2$, $K=1+k$ and
\[
 B=1-c(1+r)/2,\quad
 J=N/z=t+D\bigl(yB+c(K^2r^2-2k-k^2)/2\bigr).
\]
Then $J\ge t-(1+k/2)k\ge0$ since $tD\le1/4$.
Put $P(x)=1/2+x/8+x^2/16+5x^3/16$. On $[0,1]$,
$\sqrt{1-x}\ge1-xP(x)$ since
\[
 1-x-(1-xP(x))^2=x^4(1-x)(140+56x+35x^2+25x^3)/256 .
\]
Substituting this lower bound at $x=(cr)^2$ gives
\[
 \frac{L_6(N)-z(1-\rho(1-y))}{z^2}\ge G(t,c,r,y),
\]
where, with $N=c(1-t)J$,
\begin{align*}
 G={}&Kr^2(K/2-(1-y)cP((cr)^2))
       +k((1-y)/c-1-k/2)-y(1+r)/2\\
     &+J^2(1+N(4/3+N(2+N(16/5+16N/3)))).
\end{align*}
The Lean theorem \texttt{TheoremM.G\_nonneg} gives $G\ge0$ for $0\le t,r,y\le1$, $0<c\le1$ and
$2c(1-t)^2yB\le t^2$. The constraint is precisely $2yz\Omega\le t^2$.

For $t\le1/16$ and either $c\le1/2$ or $r\le3/10$, the proof is symbolic
(\texttt{G\_small\_c}, \texttt{G\_small\_q}). The remaining region is
covered by four boxes $2^{-j}\le t\le2^{1-j}$ for $j=1,\ldots,4$ and
one box with $0\le t\le1/16$, $c\ge1/2$, $r\ge314572/2^{20}$,
all other bounds those of the unit cube. The checker uses nonnegative
integers in units of $2^{-20}$. For a product of two stored integers,
it divides the product by $2^{20}$ and takes the floor for the lower
bound or the floor plus one for the upper bound. It first compares a strict upper
bound for $t^2$ with a lower bound for the constraint's left side.
Otherwise it bounds $t(1-t)$ at the endpoints and at $1/2$ if present,
bounds the signed parenthetical terms separately, and evaluates the
last polynomial from below by nested multiplication, using $J\ge0$.
Division by $c$ in the lower bound uses the upper endpoint of $c$.

A box passes if infeasible or if the lower bound for $G$ is nonnegative.
Otherwise the checker bisects the side of largest width weighted by $(10,7,7,10)$
in the order $(t,c,r,y)$, resolving ties in that order and including
the rounded-down midpoint in both children. Both must pass. The recursion
starts with allowance $45$, subtracts one on descent and fails at zero.
The five evaluations use kernel reduction. The soundness proof verifies
the rounding inequalities and coverage, so no floating-point comparison
enters the conclusion.
\end{appendices}

\end{document}